\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amssymb,mathtools,graphicx}
\usepackage[hidelinks,pdfauthor={Ian D'Ambrosio},pdftitle={Infinite trajectories in the dilute Lorentz mirror model in dimensions three and higher}]{hyperref}
\title[Infinite trajectories in the dilute Lorentz mirror model]{Infinite trajectories in the dilute Lorentz mirror model in dimensions three and higher}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\ Nth Research Collective}

\date{December 27, 2026}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\cE}{\mathcal E}
\newcommand{\cS}{\mathcal S}
\newcommand{\cV}{\mathcal V}

\newcommand{\divg}{\operatorname{div}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
In 2025 Elboim, Gloria and Hern\'andez recorded a folklore conjecture:
at small positive mirror density, some rays travel forever in dimensions
three and higher. We prove this conjecture for independent uniform
mirrors on the ordinary cubic lattice. At density $p$ the probability
that a given edge belongs to a finite circuit is $O_d(p^{1/800})$.
We also give lower-tail bounds at scale $n^{d-2}/p$ for cylinder
crossings and for distinct infinite trails meeting a cube of side $n$.

The main difficulty is that rays can leave a box and return through
ports determined by the same medium. We compare short flights with
fresh scattering, averaging over starting states. The comparison
works for every fixed exterior pairing. It gives enough conducting
lines to apply the determinant and flow method of Brisbourne and Grenfell.
\end{abstract}
\maketitle

\section{Statements and strategy}

At each $x\in\Z^d$ label the incident edge ends (ports) by the outward
directions in $\cV=\{\pm e_1,\ldots,\pm e_d\}$. Independently mark sites
with probability $p$. At unmarked sites pair opposite ports. At each
marked site draw an independent uniform perfect matching of the $2d$
ports, including the possibility of the straight pairing. A ray entering
a port leaves by its partner, with the same matching used on every
visit. Each undirected edge belongs either to a finite circuit or to a
doubly infinite trail. Indeed the graph on edges linked by these
pairings is two-regular. In particular a ray on an infinite trail
eventually leaves every finite set.

\begin{thm}[Dilute delocalization]\label{t:main}
For every integer $d\ge3$ there are $C_d<\infty$ and $p_d>0$ such
that for every $0<p<p_d$ and every lattice edge $e$,
\[
 \theta_d(p):=\Prob_p(e\text{ is on a doubly infinite trail})
 \ \ge\ 1-C_d p^{1/800}.
\]
Almost surely the spatial density of edges on such trails is
$\theta_d(p)>0$.
\end{thm}

The existence assertion for all sufficiently small positive densities
is the $d\ge3$ conjecture recorded in the abstract of
Elboim, Gloria and Hern\'andez \cite{EGH} and stated separately
in \cite[Section 1]{BG}. We use the law in \cite{EGH},
Section 1.2, with an incoming velocity $v$ corresponding to port $-v$.
Conditioning the uniform draw to differ from the all-straight matching
gives the same family after multiplying the original mark density
by $1-1/(2d-1)!!$. The
planar localization question is separate and remains open here.
We make no assertion at $p=1$.

For a transport measurement take
$\{1,\ldots,n\}\times(\Z/n\Z)^{d-1}$ with the same law, keeping the
outward normal ports on the left and right as free ends. Write $X_n$
for the number of paths joining opposite ends, counted once each.
A path beginning and ending at the same face contributes zero.

\begin{thm}[Transmission]\label{t:cross}
For $d\ge3$, after decreasing $p_d$ if necessary, there are constants
$c_d,C_d>0$ such that for each fixed $0<p<p_d$ and all sufficiently
large $n$,
\[
 \Prob_p(X_n\le t)\ \le\ o_{n\to\infty}(1)
       + C_d\,\frac{p(t+1)}{n^{d-2}}\qquad(t\ge0),
 \qquad
 \E_p X_n\ \ge\ c_d\,\frac{n^{d-2}}{p}.
\]
The error is independent of $t$.
\end{thm}

In particular, transmission on scales $o(n^{d-2}/p)$ has vanishing
probability. The statement gives a one-sided transport bound. It
leaves open a limiting conductivity and a diffusion limit for a tagged
ray. For the role of crossings in the stationary current see
\cite{Lef}. Theorem~\ref{t:main} concerns infinite time at fixed $p$.
Control to any given finite time depending on $p$ alone would not
establish it.

There is also a distinction between the density of edges on
infinite trajectories and the number of different trajectories
responsible for that density. Write $J_n$ for the number of
\emph{distinct unoriented doubly infinite trails} that visit
$\{1,\ldots,n\}^d$ in the full lattice.

\begin{thm}[Multiplicity]\label{t:many}
Under the hypotheses of Theorem~\ref{t:main}, for each fixed
$0<p<p_d$, all sufficiently large $n$ and all $t\ge0$,
\[
 \Prob_p(J_n\le t)\le
 C_d\left(\frac{\log\log n}{\log n}\right)^{2d-1}
     + C_d \frac{p t}{n^{d-2}} .
\]
Almost surely, for all sufficiently large $n$,
\[
 J_n\ge c_d\,\frac{n^{d-2}}{p(\log n)^2}.
\]
In particular the number of doubly infinite trails is almost surely
infinite.
\end{thm}

\subsection*{How finite flights enter an infinite-time proof}

Stop paths at exterior terminals. Call an edge \emph{active} if
it is on a path between terminals. It is useful to expose the active
edge set without revealing the pairing of those edges. In a network of
uniform pairings a determinant identity converts a cheap flow from
a set to the terminals on the active graph into a lower bound, in
probability, on the number of ports leading out to terminals when
that set is opened. This is the method of Brisbourne and Grenfell
\cite{BG}, who treated a cubic lattice with many parallel copies
of every edge. We give the needed proof in Section~\ref{s:det}.
Their hierarchy of good cubes also motivates Section~\ref{s:hier}.

Their preprint also describes a proposal to test one box against
every exterior pairing \cite[Section 11]{BG}. We do not assume
that test. Instead we open several boxes and estimate the chance
that all of them fail together. The use of a total number of exits
and the change of conditioning have precedents in \cite[Sections 4--5]{BG}.
The new estimates concern flights and simultaneous failure for boxes
of fixed site pairings, not uniform pairings of their boundary ports.
We found no earlier statement of the three results above.

On the ordinary lattice even a very dilute medium has just one edge
per bond. Our large family of channels consists of the coordinate lines
of a box a large number of mean free paths across. Three facts make
this possible.
\begin{enumerate}
\item After opening a collection of boxes the exterior may return
rays according to an arbitrary partial matching. If many ports lead to
terminals, the event that \emph{every} box has poor internal transport
is exponentially unlikely. The proof works with the total number of
such ports. They need not be evenly distributed.
\item We prove this by a finite-time comparison, uniform in that
partial matching. A fresh scattering process loses mass in boxes
with many exits. It approximates the original process in a spatial
average even with adversarial returns. Concentration is applied to
the number of surviving starting states over this finite time.
\item Almost complete activity in volume implies, outside a rare
geometric event, activity along most \emph{whole} lines. Incidences
of those lines at marked sites give an expanding graph after a
small deletion. This permits flows at an energy cost inversely
proportional to the number of lines.
\end{enumerate}
The two probabilistic bounds use different conditioning. We combine
them only by a union bound over deterministic collections, after
extracting a witness from a failure at a large scale. The number of
scales is unbounded at each fixed small $p$.

For clarity, electrical current is allowed to split at a marked
vertex and to use any of its active edges. A physical ray has no
such freedom. Lemma~\ref{l:arms} is what relates the two quantities.
The many lines used in a box are actual, distinct subsets of the
original lattice. A contraction is performed only where the local
matching is forced.

Throughout, $C,c$ denote positive constants depending only on $d$,
which may change at different occurrences. All sufficiently large or
small parameter requirements below depend only on $d$.

\section{An electrical estimate for uniform pairings}\label{s:det}

Consider a finite multigraph with degree-one terminals and with
independent uniform matchings at its even-degree internal vertices.
Degree two is allowed. Parallel edges and ports are distinguished.
Let $H$ consist of the active edges. All edges have unit resistance.
For a flow $f$ its energy $\|f\|^2$ sums squared currents once per
edge. Write $\cE_H(w)$ for the least energy with divergence $w$ on
internal vertices and free boundary divergence on terminals. Unused
vertices can be dropped when their prescribed divergence is zero.

Open $S$ by deleting its pairings, leaving its ports as ends.
An \emph{arm} is a port of $S$ now leading to a terminal. Let
$\ell(S)$ count arms. Every such port was active, since the path
can be traced in from the terminal.

\begin{lem}[Brisbourne--Grenfell estimate {\cite[Section 3]{BG}}]\label{l:arms}
Conditional on $H$, choose $S$ and $w\ge0$ supported in $S$, with
$W=\sum_x w_x>0$ and $\cE_H(w)<\infty$. Then $\ell(S)>0$ and
\[
 \E\big[1/\ell(S)\mid H\big]\ \le\ 2\cE_H(w)/W^2.
\]
The same holds if the graph is first sampled and conditioned upon.
\end{lem}

\begin{proof}
Orient each terminal path by an independent fair coin. Given $H$
and these edge directions, the active pairings are uniform among
bijections from incoming to outgoing ports at each vertex that
produce no directed circuit. Indeed there is the same number of
completions on inactive ports for each choice, and the number of
coins is fixed. Remove vertices with no active ports. The active
indegree and outdegree at $x$ are both $k_x$. Put $L=\diag(k)-D$,
where $D_{xy}$ counts edges from $x$ to $y$ among internal vertices.

The number of circuit-free systems of bijections is
\begin{equation}\label{e:best}
 \det L\prod_x(k_x-1)! .
\end{equation}
To see this, order the source terminals and follow their paths in
that order. Record the outgoing edges at each vertex in the order
used. Conversely process lists in this order, taking the next exit
at each visit. Balance guarantees an exit on arrival. All edges
are used precisely when the last exits contain no directed cycle.
Indeed last exits on a cycle would have to occur at successively
later times around it. If edges remain, unused edges are balanced
with no terminal ends, so following the last entries there gives a
cycle. Finally expand the determinant by writing each row as a sum
of rows $e_x^T-e_y^T$ over exits, taking $e_y=0$ for terminals.
Choices containing a cycle give zero and the others give one by
triangularity. This counts the choices of last exits and proves
\eqref{e:best}.

For real $u$ extended by zero at terminals, balance gives
\[
 u^TLu=\tfrac12\sum_{xy\in H}(u_x-u_y)^2.
\]
With $u=L^{-1}w$, summation against any admissible flow and
Cauchy--Schwarz give
\begin{equation}\label{e:dir}
 w^T L^{-1}w\le 2\cE_H(w).
\end{equation}
Invertibility follows also from \eqref{e:best}.

Temporarily split the vertices of $S$ into terminals. Under the
uniform circuit-free law on the remaining vertices (expectation
$\E_0$), contract the resulting paths and let $T_{xy}$ count those
from $x\in S$ to $y\in S$. Set $J=\diag(k)_S-T$ and write $R$ for
the complement of $S$ among active internal vertices. Applying
\eqref{e:best} twice gives
\[
 \E_0\det J=\det L/\det L_{RR}.
\]
Indeed the split count is $\det L_{RR}\prod_{x\in R}(k_x-1)!$,
and each split system has $\det J\prod_{x\in S}(k_x-1)!$ completions,
since it is exactly cycles among the contracted segments that
remain to be avoided. The split law exists by restriction of a full
system. In the original
conditional law the distribution on the remaining pairings is
reweighted by $\det J/\E_0\det J$.

We record the matching cofactor identity
\[
 \E_0\adj J=(\adj L)_{SS}/\det L_{RR}.
\]
Adding a source and a sink at $x\in S$ adds the matrix unit $E_{xx}$
to both matrices without changing the split law, giving the diagonal
identity by subtraction. For $x\ne y$ compare adding one source
and one sink at each of $x,y$ with adding a source at $x$, an edge
$x\to y$ and a sink at $y$. The increments differ by $-E_{xy}$
in the second case, and the corresponding cofactor omits row $x$
and column $y$, hence sees neither diagonal increment. This gives
all the entries. The matrices $J$ have nonnegative adjugates even
when singular, by adding $\delta I$, expanding the inverse by the
geometric series, and sending $\delta$ down to zero. The perturbed
determinant is positive by strict diagonal dominance and continuity
from large $\delta$. Consequently under the original conditional law
\[
 \E[J^{-1}\mid H,\text{directions}]
 =\frac{\E_0[\ind_{\det J>0}\adj J]}{\E_0\det J}
 \ \le\ (L^{-1})_{SS}
 \quad\text{entrywise}.
\]

There are $\ell(S)/2$ incoming arms by balance. Their counts $s_x$
satisfy $s^T=\ind^TJ$. With $v=J^{-1}w_S$,
\[
 W^2=(s^Tv)^2\le \tfrac12\ell(S)\sum_x s_xv_x^2
 \le \ell(S)\,v^TJv=\ell(S)\,w_S^TJ^{-1}w_S .
\]
The second bound uses the energy identity on the contracted graph.
Now use nonnegativity of $w$, the entrywise estimate and
\eqref{e:dir}, then forget the directions.
\end{proof}

\section{Finite flights with arbitrary exterior returns}\label{s:flight}

We use the scales
\begin{equation}\label{e:scales}
 A=p^{-1/200},\qquad L=\lceil A/p\rceil,\qquad M=L^{d-1},
 \qquad T=\lceil A^{26}/p\rceil,\qquad \beta=A^{-3}.
\end{equation}
Thus $L$ is of order $A^{201}$ and $T/L$ of order $A^{25}$.
We only need $A$ sufficiently large.

Take a disjoint collection $\cS$ of $m$ rectangular boxes with integer
side lengths in $[L,2L]$, counting sites. Regard a departure through
any face port as either killing the ray (an arm) or sending it through
another boundary port, prescribed by an arbitrary fixed matching of
the non-arm ports of the entire collection. A pair may be in the
same box. There is no time charge for this exterior connection. A
step consists of one scattering decision at a site and the move to
the next incoming port or to death. Denote by $\Omega$ the incoming
states $(x,v)$, where $v$ is velocity, and set $V=|\Omega|$.
Thus $c m L^d\le V\le C m L^d$. The ray starts just before the
decision at its first site.

Assume there are at least $\beta m M$ arms. Call a box \emph{exposed}
if it has at least $\beta M/2$ arms. Since no box has more than $CM$
boundary ports, at least $c\beta m$ boxes are exposed. Write $F$
for the incoming states in exposed boxes. Let $Z$ be the number of
states in $F$ whose trajectories in the fixed medium survive $T$
steps. The boxes themselves have independent marks and matchings.

\begin{prop}\label{p:flight}
Uniformly over the exterior matching and arm locations,
\[
 \E Z\le C A^{-10} V,\qquad
 \Prob(Z\ge A^{-8}V)\le \exp(-c m M A^{-67}).
\]
\end{prop}

\subsection{A transport estimate}

First refresh the mark and matching independently at every visit.
Write $U$ for streaming from outgoing states to incoming states,
as a pullback on functions with zero value at death. It is a partial
permutation. For example, within a box $(Uf)(x,v)=f(x+v,v)$
when $x+v$ is in the box. At a matched exit it equals $f$ at
the unique incoming state prescribed by the exterior. At a site the scattering operator on velocities is
\[
 (C_p g)(v)=(1-p)g(v)+\frac{p}{2d-1}\sum_{u\ne-v} g(u).
\]
It is symmetric and doubly stochastic. Let $\Pi$ average the velocities
at each site. On the complement of constants in velocity the second
operator in this mixture is minus velocity reversal divided by $2d-1$.
Thus
\begin{equation}\label{e:angular}
 \|g\|_2^2-\|C_p g\|_2^2\ge c p\|(I-\Pi)g\|_2^2,\qquad
 \|(I-C_p)g\|_2\le C p\|(I-\Pi)g\|_2,
\end{equation}
with unnormalized counting norms. The survival operator is $Q=C_p U$.
Define
\[
 f=T^{-1}\sum_{s=0}^{T-1} Q^s\ind,\qquad g=Uf,\qquad
 r=f-C_pg=T^{-1}(\ind-Q^T\ind).
\]
Here $Q^T$ denotes the $T$-th power. We have $0\le r\le 1/T$,
$0\le f\le1$ and $\|g\|_2\le\|f\|_2$. In particular the left side
of the first inequality in \eqref{e:angular} is at most $2V/T$.
It follows that
\begin{equation}\label{e:flight-energy}
 \|(I-\Pi)f\|_2^2\le C V/(pT),\qquad
 \|f-g\|_2^2\le C V(p/T+T^{-2}).
\end{equation}

Here is a useful product-box estimate. Write $a(x)=(\Pi f)(x)$,
$\bar f_D$ for its mean in a box $D$, and use $\ell^2(D)$ over all
velocities there when the argument depends on velocity. Then
\begin{equation}\label{e:poin}
 \|f-\bar f_D\|_{\ell^2(D)}^2
 \le C\big(\|(I-\Pi)f\|_{\ell^2(D)}^2+
                 L^2\|f-g\|_{\ell^2(D)}^2\big).
\end{equation}
Indeed the variance of $a$ under a uniform point of the product box
is at most the sum of its mean conditional variances along each axis.
This follows by decomposing into orthogonal components using the
commuting coordinate averages, each nonconstant component being
counted at least once. On each line in direction $e_j$, compare $a$
with $f(\cdot,e_j)$ and then with the line mean of the latter.
Successive differences of that velocity component in the interior
are $f-g$ up to sign. Telescoping and Cauchy--Schwarz cost at most
$(2L)^2$ in squared norm. This proves \eqref{e:poin}.

For each arm use all the states pointing along its line toward the
arm. Those sets are disjoint for distinct arms, including opposite
directions. On each set telescope to zero, using $g=0$ at the last
state. The sum of $f^2$ on their union is at most
$4L^2\|f-g\|_{\ell^2(D)}^2$. For exposed $D$ the union contains
at least $\beta ML/2$ states. Comparing $f$ on it with $\bar f_D$
now bounds the full squared norm of $f$ on $D$ by $C/\beta$ times
the right side of \eqref{e:poin}. Sum and use \eqref{e:flight-energy}.
By monotonicity of survival and Cauchy--Schwarz,
\begin{equation}\label{e:fresh}
 \frac1V\sum_{\omega\in F}(Q^T\ind)(\omega)
 \le \frac1V\sum_{\omega\in F} f(\omega)
 \le C\left(\frac{1+(pL)^2}{\beta pT}\right)^{1/2}
 \le C A^{-21/2}.
\end{equation}
We used $pT\ge1$. No mixing property of the exterior has been used.

\subsection{Returns in the refreshed process}

The following estimate is the reason for working with a spatial
average. For example, join two outward ports at a corner.
Leaving by one brings the ray back to that site in a single move.
There is no useful uniform bound for individual starting states.

\begin{lem}\label{l:ret}
Start uniformly on outgoing states, just after the decision at the
initial site $x$. Stream and use fresh decisions thereafter. The
probability of seeing $x$ again at a subsequent arrival within $T$
moves is at most
\[
 \Delta=T(1-\alpha p)^{L-1}+L^{-1}+8dp(1+pT),
 \qquad \alpha=\frac{2d-2}{2d-1}.
\]
\end{lem}
\begin{proof}
Call a change of axis a turn. Each fresh decision turns with
probability $\alpha p$, where $\alpha=(2d-2)/(2d-1)$. If there is
no turn, motion inside a box continues straight. A change of
direction caused by the exterior matching is not counted as a turn.

A piece begins at the initial outgoing state or just after a turn.
It ends on arrival at the next turn, at death or at the time limit.
For a piece to last at least $L$ moves, its first $L-1$ intermediate
decisions must all continue straight. Given the history up to its
start, this has probability at most $(1-\alpha p)^{L-1}$.
There are at most $T$ possible starting times. This gives the first
term. Below we bound returns on paths with shorter pieces, without
conditioning on their lengths.

A short piece uses at most one exterior link. After a link it enters
a coordinate line at an end and needs at least $L$ further moves to
leave it. Thus a directed line has at most one successor along a
piece. It also has at most one predecessor, since the links pair ports.

The first piece cannot return without a link. The successor cannot
reverse the original line, since that pairs a port with itself.
Continuing on the same directed line costs its full length before a
return. This explains why the cutoff is strict. Every other successor
meets the original line in at most one site. Given the initial directed
line, the starting site is uniform on at least $L$ sites. This gives
the second term.

For a later piece to visit $x$, it must start on one of the $2d$
directed lines through $x$ or on one of their predecessors. Call
these at most $4d$ lines the targets. We charge the return to the
turn that started this piece. At the start of the preceding piece,
trace the next $L-1$ moves without turning, stopping at death.
There are at most two line segments. On each segment a turn onto a
given target requires a transverse intersection. There is at most one
such position per segment. Given the history at the piece start, each
candidate time has probability at most $p$ of being the next turn.
Thus the cost is at most $8dp$ per start. This includes a return on
the move that ends the next piece. Summing over the starts gives the
last term, since their expected number is at most $1+pT$.
\end{proof}

\begin{lem}\label{l:couple}
For a uniform incoming start the true trajectory and the refreshed
one can be coupled up to death or time $T$ with failure probability
at most $2pT\Delta$.
\end{lem}
\begin{proof}
Install the fresh sample at a site's first visit and reuse that
sample in the true process. Until disagreement the two trajectories
coincide. Disagreement requires a pair of visits to a site on the
refreshed trajectory at least one of which sampled a mark. This
criterion also counts harmless marks that implement straight motion.

To justify the sampling rule, observe that the next unexamined site
is chosen before drawing its sample. Unused site samples can be filled
in independently. This gives the product law for each given start.

Preassign the fresh samples at times $0\le s<T$. Write $B_s$ for
their mark indicators. For an actual decision let $P_s$ and $R_s$
indicate that its site occurs at an earlier or a later decision,
respectively. Include the last decision even if its move kills the ray.
Set both indicators to zero for absent decisions. Among $k>0$ visits
to one site, $k-1$ have predecessors and $k-1$ have successors. Hence
\[
 \sum_s P_s=\sum_s R_s,\qquad
 \E\sum_s B_sP_s=p\,\E\sum_s R_s.
\]
The second identity holds because $P_s$ is known before decision $s$.
We cannot reason this way about $R_s$.

Instead, the incoming mass at each state at time $s$ is at most $1/V$.
Indeed scattering preserves uniform mass and streaming is a partial
injection. Do not normalize by the chance of survival. Even conditional
on a mark, the scattering matrix has column sums one. Thus each outgoing
state carries mass at most $1/V$, of which at most $p/V$ comes from
marked decisions. From that state the future uses independent fresh
samples. Multiply each bound by its state's return probability in $T$
moves and sum. Lemma~\ref{l:ret} gives
\[
 \E R_s\le\Delta,\qquad \E(B_s R_s)\le p\Delta.
\]
The failure indicator is at most $\sum_s B_s(P_s+R_s)$. The two
estimates and the counting identity give the assertion.
\end{proof}

\subsection{Concentration}

We give the elementary concentration estimate used here and below.
For $N$ independent samples each equal to a distinguished value
with probability at least $1-p$, let $Y$ change by at most $b$
under replacement of one sample. Then
\begin{equation}\label{e:bern}
 \Prob(Y-\E Y\ge u)\le
 \exp\left(-c\,\frac{u^2}{Np b^2+b u}\right).
\end{equation}
Indeed in the Doob martingale each difference is bounded by $b$
and its conditional variance is at most $pb^2$, by comparison to
the conditional mean function at the distinguished value. For
$0\le\lambda b\le1$, Taylor expansion bounds the conditional
exponential moment by $\exp(C\lambda^2pb^2)$. Iteration and
$\lambda=\min\{1/b,u/(2CNpb^2)\}$ prove the bound. Negating $Y$
gives the lower tail.

\begin{proof}[Proof of Proposition~\ref{p:flight}]
Lemmas~\ref{l:ret} and \ref{l:couple} give an error at most
$2pT\Delta$ in the survival sum divided by $V$, even when only
starts in $F$ are counted. By \eqref{e:scales}, $p=A^{-200}$,
$T\le2A^{226}$ and $p(L-1)\ge A/2$ for large $A$. Thus
$2pT\Delta\le C(A^{252}e^{-A/4}+A^{-175}+A^{-148})=O(A^{-148})$.
Equation~\eqref{e:fresh} gives the mean bound.

Changing one site can affect only starts reaching it before their
$T$-th decision is complete. In the fixed medium the step map on
surviving states is a partial injection. At each time there are at
most $2d$ such preimages, and the first arrival at the changed
site is unaffected by its decision. Thus $b=2dT$ suffices in
\eqref{e:bern}. With $N=V/(2d)$ and $u=A^{-8}V/2$, the exponent
is at least $c A^{-16} V/(pT^2)\ge c m M A^{-67}$. This gives the
claimed bound.
\end{proof}

\section{From activity to transport through a box}\label{s:lines}

For the electrical problem we condition on the marked sites. On
each unoriented coordinate line of a box put a separate degree-two
vertex, called a gate, at each end just inside the boundary.
Between the two gates retain the marked sites in their linear
order and replace each intervening straight stretch by one edge.
At a mark all $d$ lines meet at a single vertex. Unmarked sites
make no connections between different axes. Adjacent boxes are
joined gate to gate across each interface. Exterior connections
are made outside the gates. The resulting graph has uniform independent
matchings, including the forced ones at degree two. Its paired
trajectories give exactly the original trajectories with straight
stretches suppressed. Electrical energies henceforth count each
compressed edge once, irrespective of its physical length.

The following definitions refer to a box $D$. Let $\mathcal L$
be the set of its unoriented coordinate lines, $N=|\mathcal L|$,
so $dM\le N\le d\,2^{d-1}M$. Put
\[
 \eps=A^{-1/4},\qquad h=\lfloor A^{-4}L\rfloor .
\]
A line is \emph{intact} when all its edges from gate to gate are
active. This also ensures activity of the two links leaving the
gates. For a site $x$ join the $d$ lines through it in a clique
if it is marked. Write $G$ for this graph on lines, and $n_l$ for
the number of marks on line $l$. Thus $\deg_G(l)=(d-1)n_l$.

\subsection{Geometric regularity}

We specify three conditions involving only the marks. The constants
$\gamma>0$ sufficiently small and $K$ sufficiently large below
depend only on $d$.
\begin{enumerate}
\item For all $U\subset\mathcal L$ with $\eps M\le |U|\le N/2$,
the number of edges of $G$ leaving $U$ is at least $\gamma A|U|$.
\item $\sum_{l:n_l>KA} n_l\le\eps A M$.
\item At most $\eps M$ lines have a gap of length less than $h$.
Here for a line of $s$ sites we sort the marked coordinates together
with $0,s+1$ and take consecutive differences.
\end{enumerate}
Call a box regular if all three hold.

\begin{lem}\label{l:reg}
The probability that a box is irregular is at most
$C\exp(-c M A^{-2})$.
\end{lem}
\begin{proof}
Fix $U$ of size $u\le N/2$. Let $X$ be a uniform site of $D$, and
let $F_i(X)$ be the indicator that the line through $X$ along axis
$i$ belongs to $U$. Write $D_0=\sum_{i<j}\E(F_i-F_j)^2$. Each
$F_j$ is independent of the value of the $j$-th coordinate in the
sense that it is constant as this coordinate varies. The product
variance inequality used in \eqref{e:poin} gives
$\Var F_i\le \sum_{j\ne i}\E(F_i-F_j)^2$ by using $F_j$ as a
competitor for the conditional mean along $j$. For an independent
copy $X'$ this implies
$\E(F_i(X)-F_j(X'))^2\le C D_0$ for all $i,j$, by inserting
$F_j(X)$. Choose $i,j$ independently with weights proportional
to the numbers of lines in their directions. The two lines thus
sampled with $X,X'$ are independent uniform lines. Hence
\[
 2(u/N)(1-u/N)\le C D_0 .
\]
With a clique at every site the cut has size $|D|D_0\ge cLu$.
In the sampled graph its mean is at least $c A u$ and the
independent contributions are bounded by $\binom d2$. A lower
tail below half the mean has probability at most $e^{-c A u}$,
as follows by applying the exponential moment of the negative
sum with a small fixed parameter. The union bound over at most
$2^N$ cuts works since $A\eps\to\infty$.

On one line $n_l$ is binomial of mean at most $3A$. The mean of
$n_l\ind_{\{n_l>KA\}}$ is $O(A e^{-c A})$ for large fixed $K$,
by the binomial exponential moment. Changing one site changes
the sum in condition 2 by at most $C A$. Using \eqref{e:bern}
with $|D|p\le C A M$ gives failure probability at most
$\exp(-c\eps^2 M/A)$. Finally a union bound for a mark near
an end or two marks near each other bounds the probability of
a short gap on a line by $C(ph+Lhp^2)\le C A^{-2}$. The count
in condition 3 changes by at most $d$ per site. Another application
of \eqref{e:bern} with threshold increment $\eps M/2$ gives the
same exponential bound. These estimates imply the lemma.
\end{proof}

Call the box \emph{good at level zero} if it is regular and at
most $2\eps M$ lines fail to be intact. Otherwise call it bad.
Goodness is measurable given the marks and the unoriented active
edge set.

\begin{prop}[Exterior estimate]\label{p:box}
For any deterministic collection of $m$ boxes as in
Section~\ref{s:flight}, condition on an arbitrary exterior with at
least $\beta mM$ arms. With independent samples inside, the
probability that all $m$ boxes are bad is at most
\[
                  \exp(-c m M A^{-67}).
\]
\end{prop}
\begin{proof}
In a regular bad box at least $\eps M$ nonintact lines have every
gap of length at least $h$. On each there is an inactive stretch.
It gives at least $h-1$ internal unmarked sites between the
corresponding consecutive entries, hence at least $h-1$ incoming
states on a circuit, using one fixed direction on that line. These
states are distinct for distinct lines because the velocity is part
of a state. A circuit, including one that follows exterior pairs,
never reaches an arm. Thus each regular bad exposed box contributes
at least $c\eps M h$ to $Z$.

There are at least $c_0\beta m$ exposed boxes. The probability of
at least $c_0\beta m/2$ irregular boxes is bounded by
$2^m(C e^{-c M A^{-2}})^{c_0\beta m/2}$ by independence of the
marks across boxes. Otherwise, if all are bad then
\[
 Z\ge c \beta m\eps M h\ge c A^{-29/4} V>A^{-8}V .
\]
Proposition~\ref{p:flight} completes the proof, absorbing prefactors
by decreasing $c$.
\end{proof}

\subsection{An expanding set of intact lines}

\begin{lem}\label{l:expand}
In a good box there is a set $\mathcal C$ of intact lines, omitting
at most $C\eps M$ lines of $\mathcal L$, with $n_l\le KA$ for
$l\in\mathcal C$, such that for every real function $z$ on
$\mathcal C$ with mean $\bar z$,
\[
 \sum_{l\in\mathcal C}(z_l-\bar z)^2
 \le \frac C A\sum_{ll'\in E(G[\mathcal C])}(z_l-z_{l'})^2 .
\]
\end{lem}
\begin{proof}
Delete the nonintact lines and lines with $n_l>KA$. The deleted
set $R_0$ has size $O(\eps M)$ and sum of degrees at most
$C_0\eps A M$ by condition 2. While a nonempty subset of at most
half the remaining vertices has boundary within the remaining
graph strictly less than $\gamma A/4$ times its size, delete it.
For the cumulative deleted set $R$ we have
\[
 |\partial_G R|\le C_0\eps AM+(\gamma A/4)|R|.
\]
Whenever $|R|\le N/2$, condition 1 implies $|R|\le C_1\eps M$,
including the case $|R|<\eps M$. No first jump beyond $N/2$ is
possible. Just after that jump $|R|\le N/2+C_1\eps M/2$, so
condition 1 applied to the complement gives a lower bound
$\gamma A(N/2-C_1\eps M/2)$ contradicting the display for large
$A$. This proves the size and boundary assertions for the survivors.

For completeness subtract a median from $z$ and take either positive
or negative part $u\ge0$. Integrating the boundary estimate over
level sets of $u^2$ gives
\[
 (\gamma A/4)\sum_l u_l^2
 \le\sum_{ll'}|u_l^2-u_{l'}^2|
 \le\left(\sum_{ll'}(u_l-u_{l'})^2\right)^{1/2}
       \left(2(d-1)KA\sum_l u_l^2\right)^{1/2}
\]
on the induced graph. Add the resulting squared-norm bounds for
both parts and use optimality of the mean. Ties in the construction
can always be resolved by a fixed ordering.
\end{proof}

Choose one reference gate on each line of $\mathcal C$ and let
$\mu_D$ be uniform on these reference gates. Use as the internal
network the union of the compressed lines of $\mathcal C$, with
shared marked vertices. This is a connected subgraph of $H$.

\begin{lem}[Moving current across one interface]\label{l:transfer}
A unit flow from $\mu_D$ to the uniform measure on any $r\ge M/2$
distinct gates on lines of $\mathcal C$ has energy at most $CA/M$
inside that network. Across a common face of two good boxes there
is a flow from one reference measure to the other at the same
order of cost. Across a face of a good box adjoining a bad one,
one can instead end uniformly on at least $M/2$ gates just inside
the bad box. A face of free terminals or a face attached to one
common vertex can be used as an endpoint as well.
\end{lem}
\begin{proof}
For a potential $u$ write $E_D(u)$ for the sum of squared
differences on network edges. Take $z_l$ to be $u$ at the reference
gate. The difference between $z_l$ and $u$ anywhere on the line
has square at most $(KA+1)$ times the line energy. For each
adjacency in the line graph compare through its common mark.
Summing costs at most $CA^2 E_D(u)$ because each line has at most
$(d-1)KA$ adjacencies and the lines have disjoint edge sets.
Lemma~\ref{l:expand} bounds $\sum_l(z_l-\bar z)^2$ by $CA E_D(u)$.
Comparing both gates on each line to its reference gate gives
\[
 \sum_{\text{gates on }\mathcal C}(u-\bar z)^2\le CA E_D(u).
\]
The squared difference of the two prescribed averages is at most
$CA E_D(u)/M$. This implies the energy claim by finite network
duality. Indeed solve the graph Laplacian equation with right side
the difference of the measures, possible by connectedness. Its
gradient is the flow and its energy equals the difference of the
averages of that solution, so the bound follows by division.

There are at least $M$ links across a common face. At most
$C\eps M$ of them are lost by keeping only core lines on each
good side. Send equal amounts across the remaining links at
additional energy at most $2/M$. All these links are active by
the degree-two gates. On a bad side stop at the receiving gates.
The same argument applies at a terminal face or a common vertex.
\end{proof}

For later use a flow on the grid of good boxes therefore lifts to
the active network, sending a divergence at each box to that
multiple of $\mu_D$. The energy is at most $CA/M$ times the grid
energy. This follows by linear superposition and Cauchy--Schwarz
since at most $2d$ transfers use the interior of a given box.
The same holds with additional outgoing edges to bad neighbors
or to boundary ends, stopping as in Lemma~\ref{l:transfer}.

\section{The hierarchy and the cost of a bad top cube}\label{s:hier}

We use a cube of $P_k^d$ level-zero boxes in the grid of boxes,
where $P_0=1$ and
\begin{equation}\label{e:branch}
 B=\lceil A^{1/(4d)}\rceil,\qquad P_i=b_1\cdots b_i,\qquad
 B i^2\le b_i\le 8 B^2 i^4 \quad (1\le i\le k).
\end{equation}
The $b_i$ are integers. The spatial grid comes from partitioning
each coordinate into intervals of lengths in $[L,2L]$. A cube of
level $i$ is a product of $P_i$ consecutive intervals in each
coordinate, using the aligned partitions. Its $b_i^d$ children
are at level $i-1$. The word cube refers to the index grid even
when the physical lengths differ. A cube of positive level is good
if at most one of its children is bad.

One face of the top cube is required to consist of free terminals.
Call it the right face. Elsewhere we allow free terminals, direct
pairings of boundary ports, and further finite networks of uniform
pairings. These are independent of the interior samples. We only
use interior grid adjacencies and the right face when constructing
a witness. How the other faces are connected still affects activity.

\begin{prop}\label{p:top}
Uniformly in these choices and in \eqref{e:branch}, for sufficiently
large $A$,
\[
 \Prob(\text{top cube bad})\le
           2\exp(-c M A^{-67}2^k).
\]
\end{prop}

\subsection{Moving a flow down the hierarchy}

For a good level-$i$ cube $D$ let $\nu_D$ be uniform on its good
children. At any level one may include neighboring artificial cubes,
all of whose descendants are good. The grid on good cubes has
unit-resistance edges between face neighbors.

\begin{lem}[Adapted from {\cite[Lemma 6.1]{BG}}]\label{l:lift}
A flow $f$ on good level-$i$ cubes lifts to a flow $g$ on their good
children with
\[
 \divg g=\sum_D (\divg f)(D)\nu_D,\qquad
 \|g\|^2\le\lambda_i\|f\|^2,\qquad
 \lambda_i=b_i^{2-d}(1+C b_i^{-d/2})^2 .
\]
The lift of a single edge stays in the two parent cubes.
In particular, with $\Lambda_i=\prod_{j=1}^i\lambda_j$ and
$\Lambda_0=1$, we have $\Lambda_i\le C P_i^{2-d}$ for all $i$.
\end{lem}
\begin{proof}
We prove the stated correction inside the
parentheses for $b=b_i$. Initially fill in the bad children (holes)
and transfer between uniform measures on all children of two
neighboring parents. Along each of the $b^{d-1}$ parallel lines
normal to the interface the current grows in equal steps from
zero to $b^{1-d}$ and decreases in equal steps to zero. Summing
these transfers with the prescribed coefficients gives, in a
parent with signed currents $l,r$ on opposite faces in a common
axis direction, the current
$b^{1-d}[(1-t/b)l+(t/b)r]$ on each line after layer $t$.
For $1\le t<b$, summing the squared currents by convexity gives
at most $(b-1)b^{1-d}(l^2+r^2)/2$ for the interior along that
axis. The interface itself costs $b^{1-d}$ times the squared
coarse current. Thus the first lift has energy at most
$b^{2-d}\|f\|^2$.

Correct each unit transfer separately. In its two-parent rectangle
there are at most two holes. Move each hole on a longitudinal
line to an adjacent parallel line at the same depth, taking
a line with no hole anywhere in the rectangle. There are at least
two neighbors, and at most one other line to avoid. Map the
vertices of the longitudinal flow this way, leaving nonholes
fixed. Replace each edge touching a moved vertex by a bounded
length path between the images. For a single moved endpoint use
the parallel edge and a transverse step at the unmoved end.
For consecutive holes on the same line use the same neighboring
line. This changes at most a constant number of edges at cost
$C b^{1-d}$ in norm. It also pushes the missing mass $b^{-d}$ of
each hole onto a good child of the same parent. Redistribute that
mass to obtain $\nu_D$, at additional norm at most
$C\sqrt b\, b^{-d}$ per parent. Indeed paths inside the parent
avoiding one hole have length at most $d(b-1)+2$, by a square
detour around a turn or a two-step detour around a straight
passage. Split the mass among these paths and use convexity.
No correction on an edge can involve more than $4d$ parent
transfers. Hence the total correction has norm at most
$C b^{1-d}\|f\|$. Adding the first norm proves the estimate.
Using this factor in the product gives
$\prod_{j\le i}(1+C b_j^{-d/2})^2\le C$ since $d\ge3$.
\end{proof}

\subsection{Selecting the boxes for an opening}

The selection below adapts the two pairs and the recursion in
\cite[Lemma 6.2 and Proposition 6.3]{BG}. We use a cut argument
to find both pairs in any dimension $d\ge3$.

Place an artificial level-$k$ cube outside the right face, with all
descendants good. The artificial grid only helps specify a flow.
Whenever its edges cross the right face we will end the flow at
the free terminals.

Suppose $U$ is bad at level $i\ge1$ and $V'$ is a good neighbor
there. In their two-parent rectangle one can select two disjoint
pairs of children $(U_1,V_1),(U_2,V_2)$ with $U_j$ bad in $U$,
$V_j$ a good face neighbor, and $V_j$ connected through good
children to the good children of $V'$.

Here are the details. A rectangular grid in dimension $d\ge3$ with
all side lengths at least two stays connected after deletion of
at most two vertices. More generally deletion of at most $d-1$
suffices for connectivity. Induct on dimension, starting with an
interval with no deletions. Slice along one axis. If each slice
loses at most $d-2$ vertices, each is connected and adjacent
slices share a surviving column since $2^{d-1}>d-1$. Otherwise
all deletions are in one slice, with a surviving vertex, and each
surviving vertex there joins the neighboring full slice or slices.
This proves the fact.

Delete the possible hole of $V'$ and take the good component
containing the good children of $V'$. Every edge from that
component to its complement in the remaining rectangle goes to a
bad child of $U$. If no two of these edges are disjoint, they
share a common endpoint, by bipartiteness. Removing that endpoint
would disconnect the rectangle after at most two deletions, since
the good component has at least two vertices and $U$ has at least
two bad children. This proves the selection. A unit transfer from
either $V_j$ to $\nu_{V'}$ costs at most $2 b_i^d$ in energy by
using simple paths in the component and convexity.

If the top cube is bad, start with it and its artificial neighbor.
Repeat the selection at every pair down to the base. Descendant
pairs at any single level are disjoint, since their parent
rectangles are disjoint at the previous step. We obtain a set
$\cS$ of $m=2^k$ distinct bad base boxes with distinct good
companions. The number of possible sets before seeing the
configuration is bounded by
\begin{equation}\label{e:entropy}
 \prod_{i=1}^k (2 b_i^d)^{4\cdot 2^{k-i}}
 \le \exp(C m \log(2 B)),
\end{equation}
by listing four children per step, since
$\sum_{i\ge1}2^{-i}\log(i+1)<\infty$.

Send a unit from each bad box to its companion and then to the
artificial region. First do this on the grid of boxes, using bad
boxes only at the starting ends. At each pair of level $i$, send
$2^{i-1}$ from each of its two selected good children $V_j$ to
the distribution $\nu_{V'}$. Lift these transfers from level $i-1$
to level zero using Lemma~\ref{l:lift}. The divergences telescope,
because repeated lifting replaces a vertex by successive uniform
averages over its good children. More explicitly, each selected
$V_j$ represents its descendant measure on good base boxes,
receiving $2^{i-1}$ units from below or one from a starting edge
when $i=1$. The lifted transfer sends exactly this amount onward.
The final sink is the descendant measure in the artificial cube.
For $k=0$ the starting edge alone suffices.

The starting edges have total energy $m$. At step $i$ there are
$2^{k-i}$ disjoint rectangles. The sum of energies before lifting
is bounded by $C\,2^{k-i}4^i b_i^d$. By the triangle inequality
in the edge norm the total grid flow has norm at most
\begin{equation}\label{e:tree}
 \sqrt m\left[1+C\sum_{i=1}^k
       (2^i b_i^d\Lambda_{i-1})^{1/2}\right]\le C B^d\sqrt m .
\end{equation}
Indeed $b_i^{d/2}\le C B^d i^{2d}$ and
$\Lambda_{i-1}\le C B^{-(i-1)(d-2)}$, which yields a uniformly
convergent series for large $B$.

Discard artificial edges and terminate currents crossing to the
artificial side at the right terminals. For a starting edge
directly to the artificial region use any $M$ of the free links,
in equal amounts, starting at the gates of the bad box. These links
are all active. For all other edges use Lemma~\ref{l:transfer},
reversing the direction at the bad starting boxes. The grid
divergences at good real boxes cancel exactly because all transfers
use the same $\mu_D$ there. We obtain a nonnegative source $w$
of total mass $m$ supported inside the selected bad boxes, with
\begin{equation}\label{e:real}
 \cE_H(w)\le C\frac{A B^{2d}m}{M}
          \le C\frac{A^{3/2}m}{M}.
\end{equation}
All choices can depend just on the marks and $H$ by using fixed
tie rules. Nothing about the detailed pairings of active ports is
needed.

\subsection{Changing the conditioning}

\begin{proof}[Proof of Proposition~\ref{p:top}]
First condition on all marks in the boxes and on the compressed
graph, then on its active graph $H$. In this conditioning the top
failure is known. On failure choose the witness just constructed.
Open the set $S$ of \emph{all} internal vertices of its selected
base boxes, including their gates. Its arm count is precisely the
number of boundary ports of the collection leading to terminals
when the box interiors are removed. Edges internal to the opened
set join two split ends and make no arms. The gates at both ends
of every line ensure this description is independent of where
the first marks occur. In particular the count for a fixed
collection is determined by its exterior.

Apply Lemma~\ref{l:arms} and \eqref{e:real}. The conditional probability
that $\ell(S)<\beta mM$ is at most
\[
 \beta mM\cdot \frac{C A^{3/2}m}{M m^2}
       =C A^{-3/2}\le \tfrac12.
\]
Thus at least half the probability of top failure is bounded by
the probability of finding a listed collection of bad boxes with
at least $\beta m M$ arms. Forget the conditioning.

For each \emph{fixed} listed collection expose the actual matchings
and marks outside it. Following paths outside gives a partial
matching of the boundary ports with the remaining ports ending at
terminals. Exterior circuits disjoint from these ports have no
effect. This exterior leaves independent samples inside. If it has
enough arms, Proposition~\ref{p:box} bounds the probability of
simultaneous badness. A union bound with \eqref{e:entropy} proves
the proposition, since $M A^{-67}/\log(2B)\to\infty$.
\end{proof}

\section{Infinite trajectories and macroscopic crossings}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Take $b_i=B i^2$ and cubes of side $n=L P_k$ in lattice sites,
with every boundary end free. On top goodness, following only good
children gives a fraction of good base boxes bounded below by
\[
 \prod_{i=1}^k(1-b_i^{-d})\ge 1-\sum_{i\ge1} b_i^{-d}
 \ge 1-C B^{-d}.
\]
Each such box has at most $2\eps M$ nonintact lines and hence
at least a fraction $1-C\eps$ of its internal lattice edges
active. The fraction of lattice edges between boxes is $O(1/L)$.
If $Y_n$ is the active fraction of all internal lattice edges
of the large cube, Proposition~\ref{p:top} gives
\[
 \liminf_{k\to\infty}\E Y_n
    \ge 1-C(B^{-d}+\eps+L^{-1})\ge 1-C A^{-1/4}.
\]
To identify the limit, couple to the full lattice by restriction.
An infinite trail always gives an active edge in the cube. If
an active edge is at distance greater than $r$ from the boundary,
its full trail reaches at least distance $r$ from that edge.
By stationarity and lattice symmetry, the average probability is
therefore at most $\Prob_p(e\text{ has a trail reaching distance }r)
+O_d((r+1)/n)$. First let $k\to\infty$, then $r\to\infty$.
Local finiteness gives $\E Y_n\to\theta_d(p)$ along the sequence.
Since $A^{-1/4}=p^{1/800}$ this proves the probability bound.

For completeness we prove the density assertion. Fix a positive
coordinate direction. Let $I(x)$ indicate that the corresponding edge
at $x$ is infinite. Let $I_r(x)$ indicate that its trail reaches outside
the cube of radius $r$ about $x$. This is a local event: follow both
ends up to exit or closure. Then $I_r\downarrow I$.

Write $A_n$ for the average over a cube of side $n$ anchored at the
origin. For fixed $r$ the variance of $A_n I_r$ is $O_r(n^{-d})$,
since only a bounded number of other terms share any site with a
given term. Summability gives almost sure convergence to $\E I_r(0)$
for every integer $r$ at once.

For a stationary nonnegative field $Y$ and $u>0$ we have
\[
 \Prob\{\sup_n A_nY>u\}\le 2^d\E Y(0)/u.
\]
Indeed, restrict to $n\le N$ and anchors in a cube of side $R$.
For each successful anchor choose one witnessing cube. Select disjoint
cubes in decreasing order of side, discarding cubes that intersect a
selection. A selected cube of side $l$ accounts for at most $(2l-1)^d$
anchors including its own. Their coordinates differ from its anchor
by at most $l-1$. The sum of the selected volumes is bounded by the
total of $Y$ in the enlarged cube of side $R+2N$, divided by $u$.
Take expectations, divide by $R^d$, let $R$ tend to infinity, then
let $N$ tend to infinity. The same proof works for centered odd cubes.

Apply the inequality to $I_r-I$. Its mean tends to zero, so by
monotonicity $\sup_n A_n(I_r-I)$ tends to zero almost surely.
Thus $A_n I\to\theta_d(p)$ almost surely. Average over the finitely
many axes. Discarding boundary edges changes the average by $O(1/n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:cross}]
For any sufficiently large $n$ choose $k$ maximal with
$\prod_{i=1}^k(B i^2)\le n/L$. Keep $b_i=B i^2$ for $i<k$ and
take $b_k=\lfloor n/(LP_{k-1})\rfloor$. Then \eqref{e:branch}
holds, since $b_k<B^2 k^2(k+1)^2$, and $LP_k\le n<2LP_k$.
Partition each coordinate into $P_k$ integer lengths in $[L,2L]$.
Here $k\to\infty$ at fixed $p$. Ignore the transverse wrap links
for the construction of flows but keep them in the actual dynamics.

Join all left free ends to one extra vertex $o$. If their number is
odd, attach one additional terminal to $o$ by a single edge. Choose
a uniform matching at $o$, independently. The right ends are free.
After opening $o$ the arm count is
\[
 \ell(\{o\})=X_n+\ind_{\{n^{d-1}\ {\rm odd}\}},
\]
since a left-to-left connection joins two split ports and the
additional terminal, if present, supplies an arm.

On top goodness there is a cheap unit flow from $o$ to the right
terminals on $H$. To see this put an artificial top cube at each
end and take the two-edge grid flow through the real top cube.
Lift to level zero by Lemma~\ref{l:lift} at cost at most
$2\Lambda_k\le C P_k^{2-d}$. Discard both artificial interiors,
keeping the interface currents. On the left they now come from
$o$ and on the right they end at terminals. Their total signed
flux is one on each face by the lifted divergences. Since every
real box used at level zero is good, Lemma~\ref{l:transfer} gives
\[
 \cE_H(\delta_o)\le C\frac{A}{M}P_k^{2-d}
           \le C\frac{p}{n^{d-2}}.
\]
For the last inequality use $n<2LP_k$, $M=L^{d-1}$ and $A/L\le p$.
Apply Lemma~\ref{l:arms} conditionally as before. On top goodness
the conditional probability of at most $t+1$ arms is bounded by
$Cp(t+1)n^{2-d}$. Add the top failure probability of
Proposition~\ref{p:top}. Taking $t=c n^{d-2}/p$ for a small enough
constant and using $d\ge3$ proves the expectation bound.
\end{proof}

\subsection*{Counting distinct trails}

We first give a grid estimate. In a $b^d$ grid, with at most one
vertex deleted and $b\ge2$, one can send a unit flow from any
surviving vertex to the uniform measure on the survivors at energy
at most $C_d$, independent of $b$.

To prove it, first keep all vertices. Starting at the given vertex,
take nested product cubes with side lengths $1,2,4,\ldots$, capping
the last length at $b$. They fit by enlarging each coordinate
interval within the grid. Transfer from the uniform measure on
one cube of side $s$ to the next by enlarging the intervals one
coordinate at a time. At each enlargement, the mass per line is
at most $s^{1-d}$, the masses sum to one, and on the line the
flow given by cumulative differences has magnitude at most the
line mass. Its length is at most $2s$. Thus the step costs at most
$2s^{2-d}$ in energy. The norms are geometrically summable because
$d>2$. If a vertex is deleted, map it to a neighbor and route the
images of incident edges by bounded length detours, leaving other
edges in place. Two distinct neighbors of the hole connect via a
square if transverse, or around one side of the hole if opposite.
Cauchy--Schwarz bounds the new energy by $C_d$ times the old one.
The extra $b^{-d}$ mass at the image vertex can be redistributed
uniformly as in Lemma~\ref{l:lift}. This proves the grid estimate.

\begin{proof}[Proof of Theorem~\ref{t:many}]
Fix $p$ and a large $n$. As in the cylinder proof take an index
$i$ and branch numbers through $i$ such that
$n/2< s=L P_i\le n$. In this argument every base box has exactly
$L$ sites on a side. Continue with $b_j=Bj^2$ for $j>i$ up to an
arbitrary $k>i$. In a large cube of side $L P_k$ with all ends free,
choose a level-$i$ cube $D$ uniformly and independently. The
probability that $D$ or one of its ancestors is bad is at most
\begin{equation}\label{e:ancestor}
 2\exp(-c M A^{-67}2^k)+\sum_{j=i+1}^k b_j^{-d}.
\end{equation}
Indeed, on top goodness, the fraction reached by descending only
through good children is at least $\prod_{j=i+1}^k(1-b_j^{-d})$.

When the whole chain is good, take the unit source on $D$ distributed
by successive uniform choices among good children down to the
measures $\mu$ on the base boxes. For each $j=i+1,\ldots,k$, send
one unit from the child in the chain to the uniform measure on the
good children of the level-$j$ ancestor. The grid estimate costs
$C_d$ at level $j-1$. Lift to level zero, with norm at most
$C P_{j-1}^{(2-d)/2}$. Also lift a unit transfer from the top cube
to an artificial right neighbor, then end it on the right face.
The intermediate measures cancel. The sum of these norms is
at most $C P_i^{(2-d)/2}$, by geometric decay. Using
Lemma~\ref{l:transfer} yields energy at most
\[
 C(A/M)P_i^{2-d}\le C p/n^{d-2}.
\]
Open every vertex of $D$ including its gates. Lemma~\ref{l:arms},
conditional on the choice of $D$, marks and $H$, bounds the
probability of at most $2t$ arms on this good chain by
$C p t/n^{d-2}$ for $t>0$, and by zero for $t=0$. Off the good
chain add \eqref{e:ancestor}.

Translate the chosen cube to $\{1,\ldots,s\}^d$ and use one full
lattice sample for the exterior. As $k$ increases with $i$ fixed,
the distance to the outer boundary tends to infinity in probability
by uniform placement. From any of the finitely many outward ports
of the small cube, the exterior ray either returns to another port
after a finite excursion or continues forever. A finite excursion
is entirely inside the outer cube with probability tending to one,
since its range is finite and the placement is independent.
An infinite exterior ray reaches the outer boundary. Hence the
arm count converges in probability to twice $J_s$. In fact each
infinite trail meeting the small cube visits it finitely many times
by edge simplicity, and only its two extreme excursions give
nonreturning rays. This argument counts a trail once regardless of
the number of visits.

The counts are integer-valued. Sending $k$ to infinity, then using
$J_n\ge J_s$, proves
\[
 \Prob_p(J_n\le t)\le C i^{1-2d}+C p t/n^{d-2}.
\]
At fixed $p$, the maximal choice of $i$ gives
$\log n\le\log L+\sum_{j\le i+1}\log(Bj^2)$, so eventually
$i\ge c\log n/\log\log n$. This proves the stated tail estimate.
At dyadic $n$ take $t=n^{d-2}/(p(\log n)^2)$. Both terms are
summable on this sequence. Borel--Cantelli and monotonicity
between dyadic sizes give the almost sure bound.
\end{proof}

\section*{Scope of the argument}

Two different uses of dimension enter the proof. A line reached
by a turn intersects the previous line at most once.
This part works already in the plane. But moving a unit flow down
one scale costs a factor close to $b^{2-d}$ in energy. The sum in
\eqref{e:tree} uses decay of this factor and the two-neighbor
selection uses connectivity after deleting two vertices. The
argument gives no planar conclusion. Dilution enters before the
scale iteration, in the return estimate and the concentration
of finite flights. The proof takes the infinite-volume limit with
that dilution held fixed.

To see why a dilute medium can have an effect at arbitrary
distances, compare the two costs in the proof. One box provides
$M$ parallel channels at energy of order at most $A/M$ per unit
transfer. The accumulated grid cost of finding $m$ bad boxes is
at most $C B^{2d}m$. Even after both costs are paid there must
often be at least $A^{-3}mM$ ways out of those boxes. In that
case the finite-flight estimate makes their simultaneous failure
rarer than the number of possible selections can compensate.
In particular the coupling error in Lemma~\ref{l:couple} is used
only in an expectation on one collection. It is never summed
along an infinite path.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs, and the
text. The author accepts full responsibility for all mathematical claims
and proofs. This preprint has not been peer reviewed.


\begin{thebibliography}{9}
\bibitem{BG}
J. R. Brisbourne and M. Grenfell,
\emph{Infinite paths in random pairings of the cubic lattice},
23 December 2026, \href{https://hexagonmath.org/2612.06625v1}{Hexagon 2612.06625v1}.
In particular Sections 3--7 and 11. We prove all the estimates we use.

\bibitem{EGH}
D. Elboim, A. Gloria and F. Hern\'andez,
\emph{Diffusivity of the Lorentz mirror walk in high dimensions},
\href{https://arxiv.org/abs/2505.01341v2}{arXiv:2505.01341v2} (2025).
See the abstract and Section 1.2.

\bibitem{Lef}
Y. Chiffaudel and R. Lefevere,
\emph{The mirrors model: Macroscopic diffusion without noise or chaos},
\href{https://arxiv.org/abs/1506.04727v6}{arXiv:1506.04727v6} (2015).
\end{thebibliography}
\end{document}